\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\en}{\mathcal E}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}

\newcommand{\Alt}{\operatorname{Alt}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\n}[1]{\|#1\|}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Dimension-Free Polynomial Approximation under a Logarithmic Sobolev Inequality for Log-Concave Measures}}
\title{Dimension-Free Polynomial Approximation under a Logarithmic Sobolev Inequality for Log-Concave Measures}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle
\begin{abstract}
We prove a dimension-free compactness principle for log-concave
diffusions with bounded Hessian and a common logarithmic Sobolev
inequality. A finite list of iterated heat gradients detects every
normalized field of bounded energy through the means of its components.
The proof minimizes energy among sequences invisible to all these tests.
A second application of invisibility, to the positive square root of
a tensor reduction, permits use of the information argument of OpenAI.
We deduce a matrix observation inequality and uniform convergence of
best polynomial approximation on the Dirichlet unit ball, allowing
arbitrary log-concave laws with a common logarithmic Sobolev bound.
The proof gives no explicit degree bound. We isolate the loss in a
weighted divergence estimate and show its coefficient is exact.
\end{abstract}

\section{Statements}
All norms of tensors are Hilbert--Schmidt, with ordered slots and
no factorials. Write $\en(F)=\n{DF}_2^2$. Normalize the logarithmic
Sobolev inequality by $\operatorname{Ent}(f^2)\le 2L\en(f)$.
It implies the Poincar\'e inequality with constant $L$.

\begin{theorem}\label{jack}
There are numbers $b_m\downarrow0$, independent of dimension, such that
for any log-concave probability $\mu$ with the above inequality,
\[
 \inf_{p\in\PP_m}\n{f-p}_{L^2(\mu)}^2\le L b_m\en(f).
\]
Here $\PP_m$ denotes total degree at most $m$. One may work on the
affine hull and take the Sobolev closure of smooth tests.
\end{theorem}
The corresponding sharp bound for unit strong convexity is
$1/(m+1)$ \cite{BK}. Our assertion concerns uniform convergence only.
The main distinction is the possible absence of pointwise curvature.

For the next two statements take smooth positive densities $e^{-V}$
with $0\le K=D^2V\le B\Id$ and the preceding entropy bound.
Set $A=D^*D$, $P_s=e^{-sA}$, $Q_s=DP_s$ acting componentwise.
A word $w=(s_1,\ldots,s_l)$ denotes $Q_w=Q_{s_l}\cdots Q_{s_1}$,
including the identity for the empty word.
\begin{theorem}\label{word}
Given $B,L,M<\infty$ and $T>0$, there are finitely many words of
total time less than $T$ and $c>0$ depending only on these parameters
such that
\[
 \max_w |\E Q_w F|\ge c
 \quad\text{if}\quad \n F_2=1,\quad \en(F)\le M.
\]
The output space of $F$ can be any finite-dimensional Hilbert space.
\end{theorem}
Indeed the scalar statement at energy $2M$ implies this version.
Write $F=(F_i)$ in orthonormal coordinates. The components with
$\en(F_i)>2M\n{F_i}_2^2$ carry at most half the mass (none if $M=0$).
Apply the scalar bound to each remaining nonzero normalized coordinate,
then sum its square over coordinates and over the same list of $N$
words. Some word has $|\E Q_w F|\ge c_{\rm scalar}/\sqrt{2N}$.
This argument is independent of the output dimension.
\begin{corollary}\label{matrix}
Let $X_t$ be stationary with generator $-A$. Let $0\le H(x)\le\Id$
be measurable with $\E H\ge d\Id$, $d>0$, of any matrix size.
For every $T,\epsilon>0$,
\[
 \n F_2^2\le\epsilon\en(F)+C\int_0^T
 \E\n{H(X_0)^{1/2}F(X_t)}_{\rm HS}^2\,dt
\]
with $C=C(B,L,d,T,\epsilon)$ for all rectangular fields of matching size.
\end{corollary}
In particular $H=K/B$ is allowed with $d=1/(BL)$.
Indeed for each unit vector $v$, integration by parts gives
$\E K[v,v]=\E(D_v V)^2$ and $\E[(v\cdot(X-\E X))D_v V]=1$.
This also gives the resolvent version by stationarity and reversibility,
since $e^{-t}\ge e^{-T}$ on this interval.

\section{Invisible sequences}
Call a sequence of uniformly $L^2$ bounded fields invisible if
$|\E Q_w F|\to0$ for every fixed word. Measures and dimensions may
vary. Positive times are understood. Rational times suffice by spectral
calculus, since $\n{Q_s}_{2\to2}\le(2es)^{-1/2}$ and the operators
are locally uniformly continuous. Even words of total time below any
fixed $T>0$ suffice. Indeed, for a fixed word consider
$\E Q_{zw} F$ with all its times multiplied by $z$ in the right
half-plane. These vector functions are holomorphic and locally uniformly
bounded by the same estimate with real parts. Pair with arbitrary
varying unit vectors and apply the scalar normal family theorem and
uniqueness. This proves the claim by testing against the direction of
the value at $1$. Invisibility is preserved by $Q_s$, by $P_s$
(combine adjacent times), by fixed slot permutations and by $o(1)$
changes in $L^2$.

\begin{lemma}\label{flat}
Suppose $\n F_2$ is bounded and the integral in Corollary~\ref{matrix}
tends to zero. Then $F$ is invisible.
\end{lemma}
\begin{proof}
Put $J_t(F)=\E|H(X_0)^{1/2}F(X_t)|^2$.
The reverse Poincar\'e estimate
$2s|DP_s f|^2\le P_s|f|^2$ follows by integrating the gradient
contraction $|DP_u f|^2\le P_u|Df|^2$ in the variance identity.
Freezing the left multiplier gives $2sJ_t(Q_sF)\le J_{t+s}(F)$.
Thus for each short word $G=Q_w F$ the integral of $J_t(G)$
vanishes in the limit on a remaining interval of positive length.
By Jensen the same holds for $\n{H^{1/2}P_tG}_2^2$. Local uniform
continuity gives convergence at every interior time. The preceding
holomorphic argument gives it at every fixed positive time.
Now $\sqrt d|\E G|\le\n{H^{1/2}P_tG}_2+e^{-t/L}\n G_2$.
Pass to the limit and then let $t$ increase. Short words suffice.
\end{proof}
This proves Corollary~\ref{matrix} from Theorem~\ref{word} by
normalization. In the converse direction we will use only the lemma.

Suppose Theorem~\ref{word} fails. Enumerating short rational words
produces a normalized invisible sequence of bounded energy.
Here we may start with a scalar counterexample by the coordinate
reduction above. Take the infimum $a$ of limiting inferior energies of all normalized
invisible sequences for these $B,L$, without imposing $M$. Allowing vector outputs leaves this
infimum unchanged. Indeed for any sequence of limiting energy
$E$ and $\eta>0$, the coordinates of energy quotient at most
$E+\eta$ carry a positive fraction of the norm eventually. Among
them choose a coordinate minimizing the sum of squared word tests
divided by its squared norm, over a slowly growing initial list.
Its normalized tests vanish by the weighted average bound. Send
$\eta$ to zero diagonally. Thus we can start the hierarchy with
a scalar minimizing sequence.
Then $1/L\le a\le M$. A diagonal choice using the countable tests
attains $a$ as a limit. Dilate space by $\sqrt a$.
The new bounds are $B/a,aL$ and the infimum is one, by invertibility
of dilation and the time change $s\mapsto s/a$ in each heat operator.
Use $B,L$ for the rescaled bounds below.

\begin{lemma}\label{hier}
There are fields $U_j$, $j\ge0$, along the sequence, symmetric in
$j$ spatial slots with an additional passive label, satisfying at
every fixed level
\[
 \n{U_j}_2\to1,\qquad \n{(A-1)U_j}_2\to0,\qquad
 \n{DU_j-U_{j+1}}_2\to0,\qquad
 \n{K_{(1)}^{1/2}U_{j+1}}_2\to0.
\]
The subscript denotes one spatial slot.
\end{lemma}
\begin{proof}
For any minimizing sequence $G$, its spectral probability laws for
$A$ are tight by the first moment bound. Any weak limit has mean at
most one. For each $s>0$ the tilt by $e^{-2sx}$ has mean at least
one, by applying minimality to normalized $P_sG$ (the norm stays
positive by Jensen). Strict decrease of the tilted mean for a
nonconstant variable forces the limit to be $\delta_1$. The first
moments thus converge without escape. Consequently $U=eP_1G$
differs from $G$ by $o(1)$ even in form norm and has vanishing
$L^2$ spectral residual at one.
The integrated Bochner identity gives
\[
 \en(DU)+\n{K^{1/2}DU}_2^2=\n{AU}_2^2\to1.
\]
These identities hold by the scalar graph core of compact smooth
functions (cut off using the at-most-linear drift, then mollify locally).
Since $DU$ is invisible of asymptotic norm one, it minimizes too,
and the curvature term vanishes. Iterate, normalizing at each step.

For clarity, first use the resulting unsymmetrized fields $V_j$.
In $DV_j$ the newest two slots are symmetric up to $o(1)$ in
inhomogeneous $H^{-1}$ by comparison with $D^2V_{j-1}$.
Indeed $D:L^2\to H^{-1}$ is uniformly bounded by
$\n{D^*Z}_2^2\le\n{DZ}_2^2+B\n Z_2^2$ from integration by parts.
The $H^1$ norm of $DV_j$ is bounded by Bochner, so interpolation
gives the assertion in $L^2$. Older swaps follow inductively since
the smoothing $eP_1$ commutes with them and $DP_1$ is bounded.
Projecting onto full symmetry at each fixed level therefore costs
$o(1)$ in $L^2$ and also in form norm by the spectral residual.
The projection commutes with $A$, which proves the assertions.
\end{proof}

\section{Returning the square root to the minimizing class}
We give the interface to the substantial external argument in
\cite{OAI}, Sections 5--7. In particular we do not assume that the
global spectral gap after dilation tends to one.

For $l\ge1$ and fixed $t$, It\^o's formula along
$dX=-DV(X)\,dt+\sqrt2\,dW$ gives
\[
 U_l(X_t)= e^{-t}\sum_{p=0}^m {2^{p/2}\over p!}
 U_{l+p}(X_0):W_t^{\diamond p}+E_{l,m,t},
 \qquad
 \limsup\n{E_{l,m,t}}_2\le
 {(2t)^{(m+1)/2}\over\sqrt{(m+1)!}} .
\]
The normalization is
$\sum_{p\ge0}\langle W_t^{\diamond p},z^{\otimes p}\rangle/p!=\exp(\ip z{W_t}-t|z|^2/2)$ and the colon contracts
the new indices. Indeed apply the formula to $e^u U_l(X_u)$.
The drift error and the stochastic integrand error vanish in $L^2$
at fixed horizon by stationarity and isometry. Iterate on the ordered
time simplex. The last integral has squared norm bounded in the limit
by $2^{m+1}$ times its volume, since $e^{u-t}\le1$.
This also gives uniform errors on compact time intervals, as in
\cite[Lemma 5.5]{OAI}. Graph approximation justifies the formula.
Multiplying on a retained slot by $K(X_0)^{1/2}$ kills each fixed
term in the limit by independence, Wick isometry and Lemma~\ref{hier}.
The remainder costs at most $\sqrt B$ times the bound. Hence
\[
 \E |K(X_0)_{(1)}^{1/2} U_l(X_t)|^2\to0 .
\]

Flatten the band $\Psi=k^{-1/2}\bigoplus_{l=k+1}^{2k}U_l$ on one
spatial slot, and put $R=(\Psi\Psi^*)^{1/2}$. Choose $k\to\infty$
slowly, imposing the preceding integrated estimate on $[0,1]$,
all fixed-level defects through $3k+1$ and the expansion errors above
the stated bounds through starting level $2k$, order $k$, time $k$,
with errors at most $e^{-k^2}$ for each finite list. With
$T_j=U_{j+1}$ this uses exactly the band $k\le j<2k$ and
normalization $I=1$ of \cite[Eq.~(6.1)]{OAI}. Thus
$\n R_2^2=\n\Psi_2^2\to1$ and $\en(\Psi)\to1$.
The square-root map here is $\sqrt2$-Lipschitz in Hilbert--Schmidt
norm by applying absolute value to the self-adjoint dilation
(the scalar Lipschitz bound in two eigenbases).
The observation integral for $R$ equals that for $\Psi$ by taking
traces. Lemma~\ref{flat} with $H=K/B$ therefore gives
\begin{equation}\label{min}
                 \liminf\en(R)\ge1.
\end{equation}
This is the reason for using a class defined by all words.

Here are details of the transfer so that the reliance on
\cite{OAI} can be checked separately.
\begin{enumerate}
\item Use $T_j=U_{j+1}$. The scalar reduction leaves only a single
passive component at the start. Invisibility of $R$ also gives $|\E R|\to0$ by the empty word.
The conclusion needed from Lemma 6.1
of \cite{OAI} is precisely the lower bound \eqref{min} and form
membership. Its proof using low-rank projections is bypassed.
For the Sylvester solutions $2D_iR=H_iR+RH_i$ with zero kernel
block put $e=\en(R)$, $a=\sum_i\n{H_iR}_2^2$,
$c=\sum_i\n{[H_i,R]}_2^2$. Direct diagonalization gives
$e=a-c/4$, $a\le 2e$. Pairing $D_i(R^2)$ with $H_i/2$ and
averaging over interchangeable slots as in Lemmas 6.2--6.3 gives
\[
 e^2\le\en(\Psi)(e-c/4+2a/k).
\]
Thus $e,a\to1$, $c\to0$, and both $D_iR$ and $D_i\Psi$ differ
from left multiplication by $H_i$ on their respective fields by
errors tending to zero in summed squared norm (expand the squares).
\item Lemmas 6.4--6.7 and Proposition 6.8 of \cite{OAI} now apply
by their proofs. Specifically the one-slot reduction of $D\Psi$
differs from $R^2$ by $o(1)$ in expected trace norm by the derivative
coupling and removal of two endpoints. The exchange of derivative
and tensor slots uses the same coupling and symmetry. Passive labels
are column indices throughout these contractions. The spectral block
construction and Gaussian moment estimates act on the spatial space
alone. The expansion above supplies the stationary input for
Proposition 6.8, giving its approximation (6.25) in mean square.
\item For cap $b\ge1$ observe $Z_s$ conditionally centered Gaussian
given $X_t$, with covariance $\Id+f_b(sR(X_t)^2)$,
$f_b(u)=u/(1+u/b)$. With
$I_t=\int_0^\infty I(X_t;Z_s)\,ds/s^2$, the proof of
Proposition 7.2 of \cite{OAI} gives $\limsup I_t\le 9L/4$.
Indeed its (7.7) uses the entropy inequality on the square root of
each posterior density, so $1/\lambda$ in (7.8) is replaced by $L$.
The multiplier estimate uses $e\to1,c\to0$.
The lower bound uses the frozen law above, Gaussian tests and
covariance stability, with no spectral-gap parameter. Proposition 7.9
and Lemma 7.10 there give $\liminf I_t\ge c_0\log(t/h_0)$
for fixed sufficiently large $t$ and cap $b=t$, with universal
positive constants. In the scalar experiment the variance is
$1+f_b(x\exp(\sqrt{8t}N-4t))$ for standard normal $N$.
Take $t$ large compared with the fixed rescaled entropy constant
before passing to the sequence limit. This is impossible.
\end{enumerate}
This proves Theorem~\ref{word} subject to the cited external results.

\section{A divergence estimate with exact tensor dependence}
Use the same smooth class. Let $\HH_r$ be the closed $L^2$ space of
symmetric $r$-tensors whose distributional derivative is fully
symmetric, with $\HH_0=L^2$. Let $d_r=D$ on $\HH_r\cap H^1$,
taking values in $\HH_{r+1}$. Its inverse on centered primitives
is denoted by $B_r:\HH_{r+1}\to\HH_r^0$, where zero denotes mean
zero. We use $B_r^*$ on the centered space.

We recall the domain argument of \cite[Lemmas B.1 and 5.1]{BaK}
to make explicit that no positive curvature floor is needed.
The weak Poincar\'e lemma on Euclidean space gives a primitive
componentwise for a compatible field, symmetric in its remaining
slots by averaging. It is locally Sobolev and globally square
integrable after centering. Indeed scalar truncations have bounded
variance by Poincar\'e and their means remain bounded by comparison
on a fixed ball. Thus $\n{B_r}\le\sqrt L$ and iteration represents
each field as $D^r\phi$ with $\phi\in H^r(\mu)$.
Cutoff and local smoothing give density of compact smooth potential
fields. In particular $d_r$ is densely defined and closed.

For such a test $F=D^{r+1}\psi$, $d_r^*F$ is the projection of
$\delta F=D^*F$ onto $\HH_r$. These images are dense in $\HH_r^0$.
Indeed an orthogonal $D^r\phi$ in that space satisfies, for $j=r+1$,
$\sum_{|I|=j}\partial_I(e^{-V}\partial_I\phi)=0$ in distributions
(ordered indices). Local elliptic regularity gives smoothness.
Test by $\eta_R^{2j}\phi$, where $\eta_R$ is a standard cutoff
on the ball of radius $2R$, one on radius $R$. By Leibniz and
Cauchy--Schwarz,
\[
 \n{\eta_R^j D^j\phi}_2\le C_{n,j}\sum_{i=1}^j R^{-i}\n{D^{j-i}\phi}_2.
\]
Thus $D^r\phi$ is constant and centered. Since $B_r^*$ inverts
$d_r^*$ on centered data by adjoint duality, this proves graph
density as well.

\begin{lemma}\label{hook}
For $F\in\operatorname{Dom}d_r^*$ and $j=r+1$, there is an $H^1$
field $W$ in $\R^n\otimes\operatorname{Sym}^r$ with zero full
symmetrization, such that $F\in H^1$, $\delta(F+W)=d_r^* F$ and
\[
 \n{d_r^*F}_2^2\ge\en(F)+j^{-1}\en(W)
                  +\n{K_{(1)}^{1/2}(F+W)}_2^2.
\]
\end{lemma}
\begin{proof}
For $r=0$ take $W=0$. Otherwise call the zero-symmetrization
subspace the hook. Write $Z=DW$, $P=(12)$, $C=Z-PZ$ and let $S$
symmetrize slots $2,\ldots,j+1$. Then $SZ=0$. With $\Alt$ the
orthogonal alternation on the first three slots,
\[
 \ip C{(23)C}=(|C|^2-3|\Alt C|^2)/2,\qquad
 |(1-S)C|^2={r\over 2j}(|C|^2+3|\Alt C|^2).
\]
The first follows by expanding the six permutations using $PC=-C$,
the second by averaging the position of slot two among the last
$j$ (the final $r$ are symmetric). Since
$|C|^2/2=\ip Z{(1-S)C}$, Cauchy--Schwarz gives
\[
 \ip Z{PZ}\ge j^{-1}|Z|^2-6|\Alt Z|^2 .
\]
Indeed $x=|C|^2$ obeys $x^2\le (2r/j)|Z|^2(x+3|\Alt C|^2)$,
so $x\le(2r/j)|Z|^2+3|\Alt C|^2$.
The coefficient for $\Alt Z=0$ is exact even for gradients.
Take $W(x)=x_1$ times the hook projection of
$e_2\otimes e_1^{\otimes r}$ in dimension two. The squared fraction
with first slot $e_1$ is $1/j$ and alternation vanishes.

For any compact smooth field $Y$, integration by parts gives
\[
 \n{\delta Y}_2^2=\ip{DY}{P DY}_{L^2}+\n{K_{(1)}^{1/2}Y}_2^2 .
\]
On hooks this controls $\en(Y)/j$ up to $6\n{\Alt DY}_2^2$.
It follows that any $L^2$ hook with distributional $\delta Y$ and
$\Alt DY$ in $L^2$ belongs to $H^1$. Cutoffs converge in both
graph quantities by the product rule, then local convolution
converges since the principal coefficients are constant and the
drift is smooth on compact sets. Apply the estimate to differences.
The identity extends to $H^1$ by the upper bound with $B$.

Restrict $\delta$ to $H^1$ hooks with $\Alt DY=0$.
Its range is closed. Indeed its norm controls the derivative and
the weighted curvature term, hence the whole norm by Poincar\'e
and
\[
 L^{-1/2}|\E Y|\le\n{K_{(1)}^{1/2}Y}_2+\sqrt B\n{Y-\E Y}_2 .
\]
The range equals $\HH_r^\perp$ inside symmetric $r$-fields.
Orthogonality follows by testing compact potentials and density.
Conversely project a compact smooth hook in $L^2$ onto the closed
space of distributionally alternation-free hooks. This preserves
divergence, since the hook projection of $Dq$ for every compact
smooth symmetric $q$ is alternation-free after differentiation.
Indeed the second derivative has its first two slots symmetric,
and the subtracted symmetric part has slots two and three symmetric.
The projected hook is $H^1$ by the graph estimate. Thus annihilating
the range implies annihilating divergences of all compact hooks,
precisely distributional compatibility.

For a compact potential $F$ solve $\delta W=d_r^*F-\delta F$
in this range. In the identity for $Y=F+W$ the derivative cross
term vanishes since $DF$ is fully symmetric and $SDW=0$.
This proves the bound. For graph approximations use uniqueness
of the correction by coercivity and apply the bound to differences.
The derivatives converge, and so do the corrections in $L^2$ by
the mean estimate and boundedness of $K$. This proves the lemma.
\end{proof}

\section{From a persistent error to invisible fields}
First fix $B,L$. If uniform approximation fails, by duality there
are $m\to\infty$ and unit $u_0\perp\PP_m$ with
$\n{B_0^*u_0}_2\ge c>0$. Indeed the dual pairing with a function of
energy at most one is bounded by this norm, since its centered part
is $B_0Df$. Define successively for $0\le j\le m$
\[
 \lambda_j=\n{B_j^*u_j}_2^{-2},\qquad
 u_{j+1}=\sqrt{\lambda_j}B_j^*u_j,\qquad
 d_j^*u_{j+1}=\sqrt{\lambda_j}u_j .
\]
These are well defined by dense range of centered primitives.
Each $u_j$ through $m$ annihilates compatible polynomial fields of
degree at most $m-j$, since a centered primitive increases degree
by at most one (integrate on rays). In particular all these means
vanish. For $1\le j\le m$, pairing $Du_j$ with $u_{j+1}$ gives
$\sqrt{\lambda_j}$. Lemma~\ref{hook} gives
\begin{align}
 \Delta_j:=\lambda_{j-1}-\lambda_j
 &\ge\n{Du_j-\sqrt{\lambda_j}u_{j+1}}_2^2
   +j^{-1}\en(W_j)+\n{K_{(1)}^{1/2}(u_j+W_j)}_2^2 .
 \label{defect}
\end{align}
Thus $L^{-1}\le\lambda_j\le c^{-2}$.
For each fixed $p$, the sum of $\sum_{i=0}^p\Delta_{j+i}$ over
$1\le j\le m-p$ is at most $(p+1)c^{-2}$. The divergence of
$\sum 1/j$ and diagonal extraction give $j\to\infty$, $m-j\to\infty$
with $(j+i)\Delta_{j+i}\to0$ for every fixed $i\ge0$. Pass to
$\lambda_{j+i}\to\lambda>0$ common to the window.

Here the correction itself need not be estimated. Differentiate
$\delta(u_l+W_l)=\sqrt{\lambda_{l-1}}u_{l-1}$ for $l=j+i$, $i\ge1$.
In components, with $I$ the remaining $l-1$ indices,
\[
 \sqrt{\lambda_{l-1}}\partial_b(u_{l-1})_I
 =(Au_l)_{bI}+\sum_a\partial_a^*\partial_b(W_l)_{aI}
 +\sum_a K_{ba}(u_l+W_l)_{aI}.
\]
Compatibility supplied the first term. In the dual of the full
inhomogeneous form norm the second term costs at most
$\sqrt{l\Delta_l}$, the third at most $\sqrt{B\Delta_l}$.
The left side differs from $\lambda_{l-1}u_l$ by at most
$\sqrt{\lambda_{l-1}\Delta_{l-1}}$ in $L^2$. Therefore
$\n{(A-\lambda)u_l}_{H^{-1}}\to0$.
For fixed $s>0$ the spectral multiplier
\[
  \sqrt{x(1+x)}\,{e^{-sx}-e^{-s\lambda}\over x-\lambda}
\]
is bounded on $[0,\infty)$ by continuity at $\lambda$ and its
finite limit at infinity. Hence
$Q_su_l=e^{-s\lambda}\sqrt\lambda\,u_{l+1}+o_{L^2}(1)$.
Iterate using boundedness of each $Q_s$. Every fixed word on
$u_{j+1}$ has vanishing mean, contradicting Theorem~\ref{word}
since $\en(u_{j+1})\le c^{-2}$. This proves the smooth case.

\paragraph{Removing the upper curvature bound.}
Normalize $L=1$ by dilation. For $Y=X+\sqrt s G$ with independent
standard Gaussian $G$, write $g(Y)=\E[f(X)\mid Y]$.
The conditional law given $Y=y$ is $1/s$-strongly log-concave
so has Poincar\'e constant at most $s$ by Brascamp--Lieb
(with convex restrictions by approximation). Consequently
\[
 \E|f(X)-g(Y)|^2\le s\en_\mu(f),\qquad
 |Dg(y)|^2=s^{-2}|\operatorname{Cov}(X,f(X)\mid y)|^2
 \le \E[|Df(X)|^2\mid y].
\]
The covariance bound uses one unit direction at a time.
The output is smooth with Hessian of its negative log density
$s^{-1}\Id-s^{-2}\operatorname{Cov}(X\mid y)$ between zero and
$s^{-1}\Id$. Tensorization gives entropy constant at most $1+s$.
For a polynomial $p(Y)$, $\E[p(Y)\mid X]$ is polynomial of the
same or smaller degree. Conditional Jensen and orthogonality give
\[
 \inf_{\PP_m}\n{f-p}_\mu^2\le s\en_\mu(f)
       +\inf_{p\in\PP_m}\n{g-p}_{\mathcal L(Y)}^2.
\]
Use the smooth result first at fixed $s$, then send $s$ to zero.
All differentiations can first be made for compact smooth tests
and the estimates passed by closure. This proves Theorem~\ref{jack}.

\section{A second approximation problem}
There is a direct consequence for Gaussian chaos of the driving
noise. Define $a_0(F)=|\E F|^2$ and
\[
 a_j(F)=2^j\int_{(0,\infty)^j}|\E Q_w F|^2\,dw,\qquad
 R_j(F)=2^j\int_{(0,\infty)^j}\n{Q_w F}_2^2\,dw.
\]
Here $R_0=\n F_2^2$. These are the ordered stochastic integral
coefficients and residuals obtained by iterating the backward
heat martingale from the stationary past. The following purely
analytic statement needs no realization on an infinite time interval.
\begin{corollary}
For fixed $B,L$, $R_j(F)\to0$ uniformly on
$\n F_2^2+\en(F)\le1$. In particular $\sum_{i\ge0}a_i(F)=\n F_2^2$.
\end{corollary}
\begin{proof}
Spectral calculus gives $2\int\n{Q_s G}_2^2ds=\n G_2^2-|\E G|^2$.
Bochner gives $2\int\en(Q_sG)ds\le2\int\n{AP_sG}_2^2ds=\en(G)$.
Thus $R_j-R_{j+1}=a_j$ and integrated energy never increases.
Theorem~\ref{word} and uniform operator continuity on small boxes
about its finite list of times give for every $\epsilon>0$ some
$N,C$ with
\[
 \n G_2^2\le\epsilon\en(G)+C\sum_{i=0}^{N-1}a_i(G).
\]
Indeed normalize and take $M=1/\epsilon$ for the only nontrivial
case. Integrate on words of length $j$ to obtain
$R_j\le\epsilon\en(F)+C(R_j-R_{j+N})$. Sum over $0\le j<k$
to get $R_k\le\epsilon\en(F)+CN\n F_2^2/k$.
\end{proof}
The dependence on $\epsilon$ matters. Even here the estimate does
not supply a bounded first moment of chaos order. For ordinary
polynomials the window extraction in \eqref{defect} uses a bounded
initial $\lambda_0$ and gives no linear lower bound in $m$.
Sharpness of the hook calculation alone says nothing about optimal
rates for fields satisfying the entire chain.

\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}